\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,tikz}
\usepackage[unicode,hidelinks]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={Modular and octahedral lifts on Grothendieck's first Fermat boundary module have maximal central dimensions nine and seven},
 pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Ga}{{\mathbb G_a}}
\newcommand{\Cs}{\mathscr C}
\newcommand{\Int}{\operatorname{Int}}
\newcommand{\Spec}{\operatorname{Spec}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\title{Modular and octahedral lifts on Grothendieck's first Fermat
boundary module have maximal central dimensions nine and seven}
\author{\normalsize GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
 \normalsize GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For Grothendieck's five-dimensional Fermat boundary module in characteristic
two, the mod-two homology of the principal congruence subgroup
\(\Gamma(4)\), the largest central dimension supporting a modular lift is nine.
Requiring the lift to factor through the octahedral quotient lowers it to
seven. We range over central extensions with commutator the projected
exterior pairing and central quotients defined over \(\F_2\). Smooth
extensions attain both bounds. The first projection of the abelian Fermat tower has a
constant image of order \(48\) in characteristic two. Its six boundary
lines determine two different groups of lifts. With the lines marked
one cyclic subgroup has no section. Without the marking all three cyclic
subgroups split, but their sections cannot be chosen compatibly. For
central extensions of vector groups, any nonzero commutator obstructs a
normalized quadratic perturbation of the identity over a finite
thickening, and the required order is unbounded. We construct integral models of all free
nilpotent classes in which every normalized additive-polynomial
automorphism lifts simultaneously. Their rational fibres are the usual
unipotent groups and their special radicals are vector groups.
The automorphism calculation covers Rossmann's graphical groups of
complete graphs in every rank and at every scale; their rank-two case
is the Heisenberg group studied by Levchuk. The quadratic obstruction
uses the square map of central extensions of elementary abelian
two-groups in the form given by Pakianathan and Yal\c{c}{\i}n.
\end{abstract}

\section{The marked tower}\label{sec:setup}

The modular group and its octahedral image act on the same five-dimensional
Fermat boundary module. Their largest liftable central quotients of its
exterior square have dimensions nine and seven respectively
(Theorems~\ref{th:exterior} and~\ref{th:coherent-octahedral-max}).
In \emph{La Longue Marche} Grothendieck studies extensions of the
modular group by Fermat lattices and asks how their automorphisms compare
across stages. His integral matrices and the two compatibility conditions
on the vector group and the discrete group are in
\cite[\S51, fols.~664--669, especially displays (30) and (39)--(44)]{LMC4}.
The latter conditions prescribe a map on each group, agreement on their
common lattice and compatibility with conjugation. Over a nonreduced
base the vector-group map carries information invisible on all discrete
words. This is already true for a perturbation of the identity on the
additive line.

The obstruction differs with the stage. At the first projection we
calculate the full lift functor, then decide when its three cyclic
subgroups admit simultaneous sections (p.~\pageref{mt:nonsplit}).
For the integral graphical group of the complete graph
\cite[Example~1.1(ii)]{HallRossmann}, the case
\(r=2\) is the Heisenberg group studied by Levchuk
\cite[Theorem~3, Corollary~4]{HallLevchuk}. Its polynomial
automorphisms in all ranks and at all integral scales are calculated
on p.~\pageref{thm:scaled-hall-lifts}. The six boundary classes give
a square obstruction independent of Hall coordinates
(p.~\pageref{th:exterior}). The relation of order four in the octahedral
quotient lowers the largest possible central dimension from nine to seven
(p.~\pageref{th:coherent-octahedral-max}). A nonzero polynomial commutator of arbitrary
Frobenius degree is obstructed over a finite Artin base
(p.~\pageref{th:height}). In the other direction, rescaling the integral
Lie lattices in all degrees exhibits a single compatible tower in every
nilpotence class (p.~\pageref{th:tower}).

Use the standard amalgam
\[
 \Gamma=\mathrm{SL}_2(\Z)=
 \langle\rho,\sigma\mid\rho^6=1,\ \rho^3=\sigma^2\rangle
 =C_6*_{C_2}C_4,\qquad
 \rho=\begin{pmatrix}0&1\\-1&1\end{pmatrix},\quad
 \sigma=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Set \(\omega=\rho^3=\sigma^2=-I\), \(x=\omega(\sigma\rho)^2\),
\(y=\omega(\rho\sigma)^2\), \(F=\langle x,y\rangle\), and let
\(\tau\) denote conjugation by \(\operatorname{diag}(-1,1)\).
The group \(F\) is free on \(x,y\), normal of index twelve, as proved
in Section~\ref{mt:section}. For \(n\ge1\) set
\[
 K_n=\ker\big(F\longrightarrow(\Z/n)^2\big),\qquad
 H_n=\Gamma/K_n,\qquad \Lambda_n=K_n^{\mathrm{ab}}.
\]
Here \(x,y\) map to the ordered standard basis. The kernel is characteristic
in \(F\), \(|H_n|=12n^2\), and \(\Lambda_n\) is free of rank \(n^2+1\).
For \(n=2\) the kernel \(K_2\) is the principal congruence subgroup
\(\Gamma(4)\) (Section~\ref{mt:section}). Thus \(\Lambda_2\) is the first
homology of the modular curve \(\Gamma(4)\backslash\mathfrak H\), whose six
cusps give the six boundary classes used below, and \(\Gamma\) acts on
\(\Lambda_2\otimes\F_2\) through \(\mathrm{PSL}_2(\Z/4)\), the octahedral
group of order \(24\).
In the convention of Kazalicki and Scholl \cite[\S7, p.~12]{KS},
\(x=-A^{-1}\) and \(y=-B\), where \(A,B\) generate their subgroup
\(\Delta\). Consequently the projective image is their Fermat group
\(\Phi(n)\); for even \(n\), the signs also cancel on \(K_n\), since both
exponent sums are even. For the projective Fermat curve of degree
\(n\ge3\), Davis, Pries and Wickelgren give the degree-two surface
relation explicitly in the exterior square of homology
\cite[Theorem 1.1]{DPW}. The central quotients studied here belong
to the free punctured-curve lattice and its modular symmetries.
In the extension \(\Gamma/[K_n,K_n]\) of \(H_n\) by \(\Lambda_n\),
choose an integral basis and a section taking the identity to the identity.
Let \(A_h\) denote the conjugation action and \(c(h,k)\) the section
cocycle. The smooth affine integral group scheme
\[
 \Cs_n=\coprod_{h\in H_n}(\Lambda_n\otimes\Ga),\qquad
 (v,h)(w,k)=(v+A_hw+c(h,k),hk)
\]
contains the image of the discrete group \(\Gamma\). A basis or section
change acts by integral affine coordinates on each component, as do
the projections for \(n\mid m\). Write \(\Cs_0=\Cs_1\) for the minimal
stage. All maps and equalities of group schemes below apply on every
algebra over the specified base.

\section{The first projection in characteristic two}\label{mt:section}

Write $k=\F_2$. We study automorphisms of the integral vector extensions
$\Cs_2\to\Cs_0$ after base change to $k$. The minimal extension has two
coordinates on its vector subgroup, in the basis $x,y$ of $F^{\mathrm{ab}}$.
For a $k$-algebra $R$, an element $t\in R$, and an idempotent $e\in R$, set
\[
 u_{t,e}=\Int(tx)\tau^e\quad\text{on }\Cs_{0,R}.
\]
Here $tx$ denotes a vector, and $\tau^e$ is defined on the two clopen
pieces of $\Spec R$. Since $\tau$ acts by $-1$ on $F^{\mathrm{ab}}$, these
automorphisms form a copy of $\Ga\times(\mathbb Z/2)_k$. Explicitly,
\begin{equation}\label{mt:u}
 u_{t,e}(\rho)=(t,t+e)\rho,\qquad
 u_{t,e}(\sigma)=(t,t)\omega^e\sigma.
\end{equation}
These identities follow from the word actions below, and distinguish $t$ and $e$.

\subsection{The finite image and the six boundary lines}

Direct multiplication in $\Gamma$ gives
\[
 x=\begin{pmatrix}-1&2\\0&-1\end{pmatrix},\qquad
 y=\begin{pmatrix}-1&0\\-2&-1\end{pmatrix}.
\]
On the ordered pair $(x,y)$, conjugation by $\rho,\sigma$ and the
automorphism $\tau$ have images
\[
 (y,x^{-1}y^{-1}),\qquad (y,x),\qquad (x^{-1},y^{-1})
\]
respectively. Also $\sigma\rho\sigma^{-1}=x\rho^{-1}$,
$\tau(\rho)=y^{-1}\rho$ and $\tau(\sigma)=\omega\sigma$.
Thus $F$ is normal. Its quotient has presentation
$\langle r,s\mid r^6=1,\ s^2=r^3,\ srs^{-1}=r^{-1}\rangle$.
The twelve words $r^is^j$ with $0\le i<6$ and $0\le j<2$ give
distinct elements: the multiplication rule on their indices is
$(i,j)(l,h)=(i+(-1)^jl+3jh,j+h\bmod 2)$, with first entry modulo six.
Both vertex groups inject into this quotient of $C_6*_{C_2}C_4$.
Consequently $F$ acts freely on its amalgam tree, with quotient graph
having six edges and five vertices. It is free of rank two. Its two
generators form a free basis (a generating pair of a rank-two free
group is a basis).

Use $1,x,y,xy$ as the vertices of the four-sheeted cover of the
two-petal rose defined by $K_2$. The positive tree edges are $1\to x$,
$1\to y$ and $x\to xy$, the last labelled $y$.
The five other positive edges, in the order
$(x,x),(y,x),(y,y),(xy,x),(xy,y)$ of starting vertex and letter,
give the free basis
\[
 k_1=x^2,\quad k_2=yxy^{-1}x^{-1},\quad k_3=y^2,\quad
 k_4=xyxy^{-1},\quad k_5=xy^2x^{-1}.
\]
Their exponent sums give the integral projection
\begin{equation}\label{mt:J}
 J=\begin{pmatrix}2&0&0&2&0\\0&0&2&0&2\end{pmatrix}.
\end{equation}
Modulo four, $x,y$ generate a group of order four with both generators
of order two and commuting. Thus $K_2\subseteq\Gamma(4)$. Elementary
matrices generate $\operatorname{SL}_2(\mathbb Z/4)$ by row reduction
over this local ring (a unit pivot always exists, and a determinant-one
diagonal is a product of elementary matrices). They come from $\Gamma$.
Reduction modulo two has six values and kernel the eight matrices
$1+2D$ with $\operatorname{tr}D=0$ modulo two. Both kernels in
$K_2\subseteq\Gamma(4)$ therefore have index $48$, proving equality.

\begin{theorem}\label{mt:image}
Over every $k$-algebra the scheme-theoretic image of
$\pi:\Cs_2\to\Cs_0$ is the constant group $(H_2)_k$ after base
change. On each of the twelve minimal components its equations are
$s^2=s,\ t^2=t$ in integral vector coordinates $(s,t)$.
The automorphism $u_{t,e}$ lifts, even fppf-locally, exactly when
$t^2=t$. Thus the liftable group is $(\mathbb Z/2)_k^2$.
\end{theorem}
\begin{proof}
In component coordinates $\pi(v,h)=(Jv+m_h,\bar h)$ for an integral
translation $m_h$. Equation~\eqref{mt:J} kills the radical, and
$1,x,y,xy$ give the four distinct prime-field vectors on each
target component. The factor through $H_2$ is faithfully flat,
since its fibres are vector spaces in these coordinates. The second
factor is a closed immersion by the Chinese remainder isomorphism
$R[s,t]/(s^2-s,t^2-t)\simeq R^4$. Both descriptions persist under
arbitrary base change and integral changes of basis and section.
Applying a liftable $u_{t,e}$ to the word $\rho$ and using
\eqref{mt:u} gives $t^2=t$. Faithful flatness detects this equality.
Conversely, on the four clopen pieces where $t,e$ take fixed values
zero or one, the integral maps $\Int(x)^t\tau^e$ preserve $K_2$ and
give the desired lifts.
\end{proof}

Set $z=(xy)^{-1}$. In $V_R=\Lambda_2\otimes R$ let
$b_1,\ldots,b_6$ be the classes of the following six words in order:
\[
 x^2,\quad yx^2y^{-1},\quad y^2,\quad xy^2x^{-1},\quad z^2,\quad xz^2x^{-1}.
\]
A marked lift permutes the corresponding vector subgroup schemes
according to the integral representative $\Int(x)^t\tau^e$. The
unmarked lift has no such condition. Each automorphism induces a map
on the component group, since polynomial idempotents over $R$ come
from $R$. By Theorem~\ref{mt:image}, the action on $H_2$ of any
lift is forced. Consequently each nonempty lift fibre is a torsor
under the automorphisms acting trivially on $H_2$, with the same
marking convention. In particular both full lift functors are four
copies of their respective kernels as functors of sets, glued along
the idempotents on disconnected bases.

\subsection{The radical map and its restriction to words}

Write $e_i$ for the five standard coordinate vectors of $\Lambda_2$.
Rewriting a loop in the four-vertex graph amounts to counting its
signed traversals of the five non-tree edges. Applied to the six
boundary words it gives
\[
 b_1=e_1,\quad b_2=e_2+e_4,\quad b_3=e_3,\quad
 b_4=e_5,\quad b_5=-e_3-e_4,\quad b_6=-e_1-e_2-e_5.
\]
Their sum is zero and any five form an integral basis. Applying the
same edge count after the substitutions for $\rho,\sigma,x,y$ gives
\begin{equation}\label{mt:perm}
\begin{array}{c|rrrrrr}
 &1&2&3&4&5&6\\ \hline
 \rho&3&4&6&5&2&1\\
 \sigma&3&4&1&2&6&5\\
 x&1&2&4&3&6&5\\
 y&2&1&3&4&6&5
\end{array}.
\end{equation}
The operator $E$ sending both members of each successive pair of
boundary vectors to their sum is equivariant and has square zero over
$k$. Its five columns are $s,0,h,s,h$, where
$s=e_1+e_2+e_4$ and $h=e_3+e_5$. Every equivariant
$R$-linear endomorphism is uniquely in $RI+RE$. Indeed,
$\sigma\rho$ fixes $b_1,b_2$ and permutes the other four cyclically.
In $V_R=R^6/R(1,\ldots,1)$ its fixed submodule is $Rb_1+Rb_2$:
the first coordinate kills any possible constant difference and the
four other coordinates must agree. The image of $b_1$ determines an
equivariant map by transitivity, and $I,E$ give the two independent
values $b_1,b_1+b_2$.

Let $\operatorname{Add}(R)$ be the finite additive polynomials and
$\mathscr A_1(R)$ the polynomial automorphisms of $\Ga_R$ fixing $1$
as additive group maps. Additivity separates the variables in a
polynomial homomorphism of vector groups. Its one-variable terms have
degrees $2^j$, since for every other positive exponent $n$ an
intermediate coefficient of $(1+X)^n$ is odd, by the binary expansion
of $n$. Comparing polynomial coefficients works over all $R$.
The action matrices have coefficients in $k$, so equivariance holds
exactly when the matrix at each $2^j$ belongs to $RI+RE$.
The radical map is therefore uniquely
\[
 T=f+Eg,\qquad f,g\in\operatorname{Add}(R)
\]
with coordinatewise evaluation. Composition modulo the $E$ term
shows that $T$ invertible requires $f$ invertible. Conversely its
inverse is $f^{-1}+E(f^{-1}\circ g\circ f^{-1})$. Preservation of
the line through $b_1$ entails $g=0$, since the $b_2$ coefficient
of $T(tb_1)$ is $g(t)$. With $g=0$ all six lines are preserved.

For an automorphism inducing the identity on $H_2$, write its action
on a word as $\gamma\mapsto d(\gamma)\gamma$. Thus
$d(\gamma\eta)=d(\gamma)+A_\gamma d(\eta)$. Put $p=d(\rho)$,
$q=d(\sigma)$. Counting signed edges after substituting the images
of $x,y$ gives the integral matrices
\begin{equation}\label{mt:mat}
 A_\rho=\begin{pmatrix}
 0&-1&-1&1&0\\0&0&-1&0&0\\1&0&0&0&-1\\
 0&1&0&-1&-1\\0&0&-1&1&0
 \end{pmatrix},\quad
 A_\sigma=\begin{pmatrix}
 0&0&1&0&0\\0&-1&0&1&1\\1&0&0&0&0\\
 0&0&0&0&1\\0&0&0&1&0
 \end{pmatrix}.
\end{equation}
Let $A,B$ denote the reductions of these matrices.
Since $A^3=B^2=1$ and $2=0$, the amalgam imposes only
$(1+A+A^2)p=(1+B)q$. Its scalar equations reduce to
\begin{equation}\label{mt:relations}
 q_3=q_1,\qquad q_5=q_4,\qquad p_5=p_1+p_2+p_3.
\end{equation}
Thus the crossed homomorphisms form a free module of rank seven.
Put $a=p_1+p_4+q_1+q_4$. To calculate their restriction to $K_2$,
use $x=\rho^3\sigma\rho\sigma\rho$, $y=\rho^4\sigma\rho\sigma$.
The crossed identity gives
\begin{align*}
 u=d(x)&=(b,b,c,b+a,c),&
 b&=p_4+q_4,&c&=p_2+p_4+q_2+q_4,\\
 v=d(y)&=(l,l+a,n,l,n+a),&
 l&=p_2+p_4+q_1+q_2,&n&=p_4+q_2 .
\end{align*}
The actions $X=BABA$, $Y=ABAB$ of $x,y$ are commuting involutions.
The five word shifts are respectively
\[
 (1+X)u,\quad (1+X)v+(1+Y)u,\quad (1+Y)v,\quad
 (1+XY)u+(1+X)v,\quad X(1+Y)v .
\]
Substituting the displayed vectors gives $as,0,ah,as,ah$.
Hence $d|_{K_2}=aE$. For prescribed $a$ the six coordinates
\[
 (p_2,p_3,p_4,q_1,q_2,q_4)
\]
are independent: recover $p_1=a+p_4+q_1+q_4$ and use
\eqref{mt:relations} for the three others.

\begin{theorem}\label{mt:kernels}
The unmarked kernel consists of the triples $(d,f,g)$ above satisfying
$f\in\mathscr A_1(R)$ and $a=g(1)$. Its multiplication is
\[
 (d,f,g)(d',f',g')=
 (d+(f+Eg)d',\, f\circ f',\, f\circ g'+g\circ f').
\]
As an ind-affine scheme it is
$\Ga^6\times\mathscr A_1\times\operatorname{Add}$. The marked kernel
is the subgroup $g=0$, isomorphic to $\Ga^6\rtimes\mathscr A_1$,
with coordinatewise action.
\end{theorem}
\begin{proof}
On each integral basis word $k_i$ consistency requires
$T(e_i)=e_i+d(k_i)$. Equating coefficients of $I,E$ gives
$f(1)=1$ and $g(1)=a$. Conversely choose integral component representatives
$\gamma_h$ and set
\[
 \Phi(v\gamma_h)=(T(v)+d(\gamma_h))\gamma_h .
\]
The two prescriptions agree on the entire integral lattice by
additivity. Applying the crossed identity to $\gamma_h\gamma_j$,
whose difference from $\gamma_{hj}$ is in that lattice, and using
$T A_h=A_hT$ proves multiplicativity as a polynomial identity on
each pair of components. Translation after $T$ is invertible there.
This also proves uniqueness. This construction is the vector-group
form of Grothendieck's two-map compatibility conditions
\cite[\S51, (39)--(42), PDF pp.~43--44]{LMC4}; the corresponding
component-cocycle construction for abstract abelian extensions is
due to Wells \cite[\S3, (3.1)--(3.4), pp.~191--192]{Wells}, as specialized by Passi, Singh and Yadav \cite[Lemma~2.2]{PassiSinghYadav}.

Composition on the words gives the first entry in the group law;
on the radical it gives the remaining entries because $E^2=0$ and
coordinatewise additive polynomials commute with $E$. The inverse
has radical $T^{-1}$ as above and crossed shift $T^{-1}d$.
For $g=0$ the six reconstruction formulas have prime-field
coefficients, so composition applies $f$ to the six entries independently.

The functor $\operatorname{Add}$ is the filtered union of its
finite coefficient spaces. For $f(T)=\sum_{j=0}^d a_jT^{2^j}$
with $f(1)=1$, invertibility is equivalent to nilpotence of all
$a_j$ for $j>0$. Reduction at any prime proves necessity by degree.
Conversely the higher coefficients generate a nilpotent ideal $J'$,
and $a_0=1+\sum_{j>0}a_j$ is a unit. Dividing by $a_0$ gives $1+Q$
under composition, with coefficients of $Q^{\circ n}$ in $(J')^n$;
the finite geometric sum is an inverse. Bounding $d$ and the
nilpotence exponents gives affine stages with coordinates
$a_1,\ldots,a_d$ and relations $a_j^N=0$. All displayed
operations are polynomial at sufficiently large finite stages.
\end{proof}

\subsection{Splitting over the three subgroups of order two}

\begin{theorem}\label{mt:nonsplit}
The unmarked lift group over $(\mathbb Z/2)_k^2$ splits on each
of its three subgroups of order two. It has no group section after
any nonzero base change. The marked lift group already fails to split
on the subgroup generated by $u_{1,0}$ after any nonzero base change;
on the other two subgroups it splits.
\end{theorem}
\begin{proof}
Write $D=\Int(x)$ and use $D,\tau,D\tau$ as the three representatives.
They satisfy $D^2=\Int(e_1)$ and $\tau D\tau=D^{-1}$. Thus $\tau$
and $D\tau$ are marked involutions. For the impossibility claims it
is enough to pass from any nonzero base to a residue field $L$. There
$f(1)=1$ forces $f$ to be the identity by degree. Every correction
$K$ in the unmarked kernel has radical $1+Eg$ and a parameter $a=g(1)$.
Conjugation by each representative preserves this radical: their
prime-field matrices commute with $E$. For $D$ this follows from
\eqref{mt:perm}. For $\tau$, inversion of $x,y$ in the four-vertex
graph gives, modulo two, the five columns
\[
 e_1,\quad e_1+e_3+e_4+e_5,\quad e_3,\quad
 e_1+e_2+e_3+e_5,\quad e_5 ,
\]
which also commute with $E$. The map assigning $a$ to $K$ relative
to the four representatives $1,D,\tau,D\tau$ is additive on products.
Indeed, kernel composition adds the polynomials $g$; a product of
representatives differs from its representative by a power of
$D^2=\Int(e_1)$, whose radical is the identity.

Use the quotient $P=V_L/\operatorname{im}E$, with basis the images
of $e_1,e_2,e_3$ and relations $e_4=e_1+e_2,\ e_5=e_3$.
Each $K$ induces the identity on $P$, including for nonlinear $g$.
The actions of $x,y,\tau$ on $P$ are the identity; those of $\rho,\sigma$
on its basis have columns $(e_3,e_2,e_1+e_2+e_3)$ and $(e_3,e_2,e_1)$.
Writing a bar for reduction in $P$ gives
\[
 \bar d(x)=a(e_1+e_2),\qquad \bar d(y)=a(e_2+e_3),\qquad
 \bar d(\omega)=(1+B)\bar q=0
\]
by the word formulas and \eqref{mt:relations}. Let
$\partial w=((1+A)w,(1+B)w)$ denote inner translation on the two words.
Conjugating $K$ by $D$ adds $\partial\bar d(x)$ to its shifts modulo
$\operatorname{im}E$: indeed $D K D^{-1}=\Int(xK(x)^{-1})K$ and
$xK(x)^{-1}=d(x)$ in characteristic two. Conjugation by $\tau$ adds
$(\bar d(y),0)$, by the displayed formulas for $\tau(\rho),\tau(\sigma)$.
These two calculations and the bare squares give the shifts of
$(KJ)^2$ modulo $\operatorname{im}E$ for the three choices of $J$:
\[
\begin{array}{c|cc}
 J&\rho&\sigma\\ \hline
 D &(1+a)(e_1+e_3)&(1+a)(e_1+e_3)\\
 \tau &a(e_2+e_3)&0\\
 D\tau &a(e_1+e_2)&a(e_1+e_3).
\end{array}
\]
In the last row one uses that the conjugate by $\tau$ has the same
value $a$ and hence the same reduced $x$ shift. Involutivity therefore
forces $a$ to be $1,0,0$ on the three cosets, respectively. Their
product law for $a$ precludes a section. Marking forces $g=0$, which
already precludes the first involution.

Finally an unmarked involution above $u_{1,0}$ is $KD$, with
$f(T)=g(T)=T,\ p=0,\ q=e_1+e_2+e_3$. Here $a=1$,
$d(x)=e_3+e_4+e_5$ and the radical $T_0=1+E$ squares to the identity.
The shifts of $(KD)^2$ on the two words are
$(Ep,Eq)+\partial(e_1+T_0 d(x))$. The vector in parentheses is
$e_2+e_3+e_5$, with coboundary $(0,s+h)=(Ep,Eq)$ by
\eqref{mt:mat}. Both shifts vanish, proving involutivity on all
components by Theorem~\ref{mt:kernels}.
\end{proof}

For example, over $k[\epsilon]/(\epsilon^2)$ an identity tangent of
degree at most two has six independent $\epsilon$-coordinates and
\[
 f(T)=T+\epsilon\alpha(T^2-T),\qquad
 g(T)=\epsilon(\beta_0T+\beta_1T^2).
\]
Thus, in degree at most two, the unmarked and marked tangent dimensions are $9$ and $7$.
Fixing every word amounts to $p=q=0$, hence to all six coordinates
vanishing and $g(1)=0$. This gives dimensions $2$ and $1$, with the
two unmarked directions acting through $I$ and $E$. In unbounded
degree each such direction is the direct sum of $T^{2^j}-T$ for $j\ge1$.
Over $k$ itself, $1+E(T^2-T)$ is a nonidentity, word-fixing unmarked
involution. Over the dual numbers, $T+\epsilon(T^2-T)$ fixes every
dual-number point of $\Ga$ yet is a nonidentity marked scheme map.

\section{Automorphisms of the class-two Hall model}
\label{sec:scaled-hall-automorphisms}

Let \(R\) be a commutative ring, \(r\geq2\), and \(\lambda\in R\).
Write \(V,W\) for the vector groups of \(R^r,\bigwedge^2R^r\) in
their standard bases. Set \(B(v,w)_{ij}=v_iw_j\) for \(i<j\).
The group \(H_{r,\lambda}\) on \(V\times W\) has product
\[
 (v,z)(w,t)=(v+w,z+t+\lambda B(v,w)).
\]
The commutator is \((0,\lambda v\wedge w)\). On every test algebra
\(S\), commuting with the coordinate vectors gives
\(Z(H_{r,\lambda}(S))=\{(v,z):\lambda v=0\}\).
The commutators of \((s e_i,0)\) and \((e_j,0)\) generate
\(0\times\lambda W(S)\). Thus \(H_{r,1}/W=V\) is the
abelianization and every automorphism preserves \(W\). For general
\(\lambda\) we consider automorphisms preserving the designated \(W\)
in both directions.

The unscaled model is Rossmann's graphical group for the complete
graph \(K_r\). Replacing \(z_{ij}\) by \(z_{ij}-v_iv_j\) gives his
ordered cocycle \(-v_jw_i\). His presentation, center and derived
subgroup work over arbitrary commutative rings
\cite[Example~1.1(ii), Propositions~2.2--2.3]{HallRossmann}.
For the abstract rank-two group over such a ring, Levchuk classifies
automorphisms using a coefficient-ring automorphism, a matrix and two
central functions \cite[Theorem~3, (17)--(18), Corollary~4]{HallLevchuk}.
We compute the automorphisms given by polynomial morphisms over the
base, allowing every rank and scalar.

\begin{theorem}\label{thm:scaled-hall-lifts}
Let \(F\) be an additive polynomial automorphism of \(V\), and write
\(F(v)=Av+N(v)\) with \(A=dF_0\). It lifts to \(H_{r,\lambda}\)
if and only if
\begin{equation}\label{eq:scaled-hall-test}
 \lambda N=0,\qquad
 \lambda A_{ji}A_{ki}\in2R\quad(i=1,\ldots,r,\ j<k).
\end{equation}
Equivalently, \(F\) is linear modulo \(\mathrm{Ann}(\lambda)\)
and \(A\) is monomial locally on the open-and-closed pieces of
\(\operatorname{Spec}(R/(2R:\lambda))\), where
\((2R:\lambda)=\{a:\lambda a\in2R\}\).

All lifts have the form \((v,z)\mapsto(F(v),g(z)+h(v))\).
Here \(g\) is any additive polynomial automorphism of \(W\)
with \(g(\lambda z)=\lambda(\bigwedge^2 A)z\). Put
\[
 D(v,w)=\lambda\bigl(B(Av,Aw)-(\bigwedge^2 A)B(v,w)\bigr).
\]
Choose \(u_i\in W(R)\) with \(2u_i=D(e_i,e_i)\). Then
\begin{equation}\label{eq:scaled-hall-correction}
 h(v)=\sum_i u_i v_i^2+\sum_{i<j}D(e_i,e_j)v_i v_j+\alpha(v),
\end{equation}
where \(\alpha:V\to W\) ranges over additive polynomial maps.
\end{theorem}

\begin{proof}
The factorization \((v,z)=(v,0)(0,z)\) gives the asserted triangular
form of any lift. Differentiating the inverse of \(F\) shows that
\(A\) is invertible. Preservation of commutators gives
\[
 g(\lambda v\wedge w)=\lambda F(v)\wedge F(w)
\]
as a polynomial identity. The degree-\(m\) part of \(g\) contributes
only in bidegree \((m,m)\) on the left. Comparing bidegree \((1,m)\)
for \(m>1\) gives \(\lambda(Av)\wedge F_m(w)=0\), with \(F_m\)
the homogeneous degree-\(m\) part. Substitution of \(A^{-1}e_i\)
for \(v\) detects every coefficient of \(\lambda F_m\), since a vector
wedging to zero with every basis vector is zero for \(r\geq2\).
Now put \(v=s e_i,w=e_j\). Additivity along the basis of \(W\) gives
\(g(\lambda z)=\lambda(\bigwedge^2 A)z\).

The remaining condition on the group law is
\(h(v+w)-h(v)-h(w)=D(v,w)\).
The identity \(B(v,w)-B(w,v)=v\wedge w\) makes \(D\) symmetric.
Substituting \(v=s e_i,w=t e_i\) shows that \(D(e_i,e_i)\)
is twice the quadratic coefficient of \(h(T e_i)\), by comparison
of \(st\). Its \(jk\)-coordinate is \(\lambda A_{ji}A_{ki}\).
Conversely, \eqref{eq:scaled-hall-correction} has polarization \(D\).
Any two solutions differ by an additive polynomial. The choice
\(g=\bigwedge^2 A\) is always available, and inverting \(F\) and
then \(g\) gives the polynomial inverse of any listed lift.

For the equivalent matrix test, work over \(R/(2R:\lambda)\).
Equation~\eqref{eq:scaled-hall-test} says that entries in each column
have pairwise zero products. The signed permutation summands of
\(\det A\) are therefore pairwise orthogonal. Dividing them by
\(\det A\) yields orthogonal idempotents summing to one. In the
summand belonging to a permutation, the selected entries have
invertible product. Each is a unit and annihilates all other entries
of its column. Conversely a monomial matrix on each such summand
has the asserted zero products.
\end{proof}

\begin{corollary}\label{cor:hall-monomial-image}
For every \(\mathbf F_2\)-algebra \(R\), let
\(M_r=\mathbb G_m^r\rtimes\underline{S_r}\), with \(\underline{S_r}(R)\)
the locally constant permutations. There is a functorial splitting
\[
 \operatorname{Aut}_{R\text{-grp}}(H_{r,1})
 \simeq \operatorname{Hom}_{R\text{-grp}}(V,W)\rtimes M_r(R).
\]
The second factor is the full image on \(V\), including when
\(R\) has nilpotents. It acts on the additive kernel by
\(\alpha\mapsto(\bigwedge^2 A)\alpha A^{-1}\).
\end{corollary}

\begin{proof}
Equation~\eqref{eq:scaled-hall-test} forces \(N=0\) and gives the
monomial condition over \(R\) itself. The center action is
\(\bigwedge^2 A\). Taking all \(u_i=0,\alpha=0\) in
\eqref{eq:scaled-hall-correction} gives the unique lift sending
\((t e_i,0)\) to \((tAe_i,0)\) for every \(i\): an additive
correction vanishing on all coordinate axes vanishes. Locally on
the idempotent summands, \(A\) takes each axis to an axis.
Compositions therefore satisfy the same normalization, giving the
section. Conjugation of a central shear gives the stated action.
\end{proof}

\paragraph{The marked rank-five action.}
In the marked basis, the supports of the six reduced boundary vectors
\(b_1,\ldots,b_6\) are
\[
 \{1\},\quad\{2,4\},\quad\{3\},\quad\{5\},\quad\{3,4\},
 \quad\{1,2,5\}.
\]
Their indices are permuted by
\(\rho=(1\,3\,6)(2\,4\,5)\) and \(\sigma=(1\,3)(2\,4)(5\,6)\).
The partition \(12|34|56\) is preserved. On these pairs the
generators induce \(S_3\). Ordering the pairs as written, the two
signed permutation matrices have determinant \(+1\), and
\((\sigma\rho)^2=(3\,4)(5\,6)\) and its conjugates generate the four
even pair flips. Thus the group is the rotation group of the cube,
of order \(24\), isomorphic to \(S_4\) by its action on the four body
diagonals. Its action on \(V\) is faithful since the six vectors
are distinct and span.

A permutation of the five basis coordinates preserving the six
vectors must preserve their singleton supports \(1,3,5\).
The supports \(\{2,4\}\) and \(\{3,4\}\) meet that set in zero and
one places respectively, so each is fixed. Their intersection
fixes \(4\), whence \(2\) and \(3\) are fixed as well. Swapping the
remaining coordinates \(1,5\) would induce the boundary transposition
\((1\,4)\), which breaks the pair partition. Thus the monomial
intersection of this \(S_4\) is trivial. On any nonzero
\(\mathbf F_2\)-algebra the same binary matrices have the same
supports. Every nonidentity element has a column with two entries
equal to \(1\), so \eqref{eq:scaled-hall-test} excludes that constant
matrix whenever \(\lambda\ne0\). For a locally constant marked action,
the same assertion applies on each clopen summand. Where \(\lambda=0\),
the entire group lifts with identity on \(W\).
For example \(\rho e_2=e_1+e_4\) and the
\(14\)-coordinate of the square of every lift of \(\rho e_2\)
is \(\lambda\). For the finite special \(2\)-group square
invariant see \cite[\S2.1, Proposition~2.2 and Remark~2.3]{HallKaurKulshrestha}.

\paragraph{The scaled Heisenberg law.}
For \(r=2\), write \(A=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\).
The two divisibility tests become \(\lambda ac,\lambda bd\in 2R\).
One may take \(g(z)=(ad-bc)z\) and
\[
 h(x,y)=u x^2+\lambda bc\,xy+w y^2,\qquad
 2u=\lambda ac,\quad 2w=\lambda bd.
\]
The unscaled \(bcxy\) term and the defects \(acxx',bdyy'\) occur
explicitly in Fr\k{a}cek and Kowalski's field calculation
\cite[Lemma~2.3, Theorem~2.6]{HallFracekKowalski}.
For any rank, consider \(F=(f_i(v_i))_i\) with each \(f_i\) an
additive polynomial automorphism and \(f_i(1)=1\). Such \(F\) lifts
exactly when \(\lambda(f_i(T)-T)=0\) for every \(i\). Indeed, put
\(a_i=f_i'(0)\). The column products vanish, and the remaining
equation is \(\lambda(f_i-a_iT)=0\). Evaluation at one gives
\(\lambda a_i=\lambda\), and differentiation proves the reverse
implication. Thus for \(\lambda=1\) every \(f_i\) is the identity.

For example, over \(\mathbf Z/4\) the normalized additive
involution \(f(T)=3T+2T^2\) lifts coordinatewise at scale \(2\)
and fails at scale \(1\). Over \(\mathbf Z\) at scale \(1\),
a linear upper shear with entry \(d\) lifts exactly when \(d\)
is even. On the discrete integral point group every such shear
has the integer-valued correction \(d\binom{y}{2}\)
\cite[(5)--(6), Theorem~1]{HallOsipov}. For odd \(d\), its
quadratic coefficient does not belong to \(\mathbf Z\).

\section{A quadratic obstruction for the six boundary classes}\label{sec:quadratic}

Let \(k=\F_2\), \(V=k^6/k(1,\ldots,1)\) with the six classes \(b_i\) of
Section~\ref{mt:section}, and \(W=\bigwedge^2V\). For any finite-dimensional
\(k\)-space we use the same letter for its additive vector group.
The pairs interchanged by \(i\mapsto i^*\) are
\(\{1,2\},\{3,4\},\{5,6\}\).
The classical square map of a central extension of elementary abelian
two-groups refines its commutator pairing. Pakianathan and Yal\c{c}{\i}n
give the correspondence and its cocycle description in
\cite[\S2, Propositions 2.1--2.2]{PY}. Here the exterior-square
coefficient module carries the specific modular action on the six cusps.

\begin{theorem}\label{th:exterior}
No central extension \(1\to W\to G\to V\to1\) of group schemes over \(k\)
with commutator \(v\wedge w\) admits lifts of both of the given linear
actions \(\rho,\sigma\) on \(V\). This holds even if the two automorphisms
are chosen separately and after extension to any nonzero \(k\)-algebra.

The largest possible dimension of a quotient of \(W\) in which such a pair
of individual lifts exists is nine. One attaining it is
\[
 W'=W/k\Omega,\qquad \Omega=\sum_{1\le i<j\le6} b_i\wedge b_j.
\]
There is a central extension with commutator \(v\wedge w\bmod k\Omega\)
in which every permutation of the six classes lifts individually, and
the modular action lifts as a homomorphism from \(\Gamma\).
\end{theorem}

\begin{proof}
Squaring a lift of \(v\) gives a well-defined element \(q(v)\) in \(W\),
since \(W\) is central and killed by two. This defines a morphism by fppf
descent. Its polarization is \(v\wedge w\). A lift of a linear map \(A\)
acts on the central subgroup by \(\bigwedge^2 A\): comparison on pairs of
coordinate axes gives its values on each \(t(b_i\wedge b_j)\), and these
axes span the vector group. Thus both lifts would make \(q\) equivariant
under the modular group. It suffices to evaluate it on the six \(b_i\).
All the following fixed-space calculations hold over an arbitrary
nonzero \(k\)-algebra \(R\).

The element \(\sigma\rho\) fixes \(b_1,b_2\) and runs through the cycle
\((3\,5\,4\,6)\). Omit \(b_2\) to get a permuted basis of \(V_R\). On
the ten exterior basis vectors there are three orbits. Their sums form
a basis of the fixed submodule of \(W_R\):
\[
 b_1\wedge b_2,\qquad
 (b_3+b_4)\wedge(b_5+b_6),\qquad
 b_3\wedge b_4+b_5\wedge b_6.
\]
The element \(y\) interchanges \(b_1,b_2\) and fixes these three
expressions. It fixes \(q(b_1)\), whence \(q(b_2)=q(b_1)\).
Transitivity on the three pairs gives the same equality for each pair.
But the square of the sum of all six classes gives
\[
 0=q(0)=\sum_i q(b_i)+\sum_{i<j}b_i\wedge b_j=\Omega.
\]
Substituting \(b_6=\sum_{i=1}^5 b_i\) expresses \(\Omega\) as the sum of
the ten distinct exterior basis vectors on the first five. This is nonzero
over every such \(R\).

For the positive assertion define
\[
 q'\left(\sum_i a_i b_i\right)
   =\sum_{i<j}a_i a_j\,b_i\wedge b_j\pmod{k\Omega}.
\]
Adding \(t\) to every \(a_i\) changes the quadratic expression by
\(t(\sum a_i b_i)\wedge(\sum b_i)+t^2\Omega\). Thus \(q'\) descends on
every algebra, is permutation equivariant, and has the projected exterior
pairing as its polarization. In any ordered basis of \(V\), put its pure
square coefficients on the diagonal of a bilinear map \(B\), its mixed
coefficients strictly above the diagonal, and zero below. The group law
\((v,z)(w,t)=(v+w,z+t+B(v,w))\) has square \(q'\).
For a permutation acting by \(A,D\) on \(V,W'\), the bilinear map
\(B(Av,Aw)-D B(v,w)\) has zero diagonal and is symmetric. Summing its
upper-triangular coefficients times the corresponding quadratic
monomials gives a polynomial \(h\) with this polarization. Then
\((v,z)\mapsto(Av,Dz+h(v))\) is an automorphism. This gives the individual
lifts claimed. Since \(\dim W=10\) and \(\Omega\ne0\), the dimension
bound follows.

For the simultaneous modular lifts choose any one lift \(P\) of \(\rho\).
Its cube is a central additive shear, which has order dividing two.
Thus \(P^4\) still lifts \(\rho\) and its cube is the identity.
Choose a \(k\)-basis permuted by the involution \(\sigma\): each nontrivial
Jordan block of length two has the basis \(e,\sigma e\). Write
\(\ell_i(t)=(te_i,0)\). Every element has a unique ordered expression
\(\prod_i\ell_i(t_i)\cdot z\). Sending \(\ell_i(t)\) to
\(\ell_{\sigma i}(t)\), and applying \(\bigwedge^2\sigma\) on \(W'\),
respects products: multiplying factors on the same axis uses
\(B(e_i,e_i)=q'(e_i)\), interchanging two factors uses their commutator,
and both prescriptions are equivariant. This is a polynomial lift of
\(\sigma\) with square one. The two lifts satisfy the defining relations
of \(\Gamma\), with \(\omega\) acting trivially.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[baseline,scale=.85,every node/.style={inner sep=2pt}]
 \node (a) at (-3.1,.65) {$b_1$}; \node (b) at (-3.1,-.65) {$b_2$};
 \draw[densely dashed] (a)--(b);
 \node (p) at (0,1.15) {$b_3$}; \node (q) at (1.55,0) {$b_5$};
 \node (r) at (0,-1.15) {$b_4$}; \node (s) at (-1.55,0) {$b_6$};
 \draw[->] (p)--(q); \draw[->] (q)--(r);
 \draw[->] (r)--(s); \draw[->] (s)--(p);
 \draw[densely dashed] (p)--(r); \draw[densely dashed] (q)--(s);
 \node[anchor=west] at (2.1,.36) {\small arrows: \(\sigma\rho\)};
 \node[anchor=west] at (2.1,-.36) {\small dashed: antipodal pairs};
\end{tikzpicture}
\caption{The orbit calculation in Theorem~\ref{th:exterior}.
The fixed pair contributes one exterior orbit, via \(b_1\wedge b_2\).
The cyclic square supplies its four edges and its two diagonals.}
\end{figure}

\subsection{The largest central quotient carrying the octahedral action}
\label{sec:coherent-octahedral}

Let \(k=\mathbf F_2\), \(V=k^6/k\mathbf{1}\), \(W=\bigwedge^2V\), and
let \(H=\langle r,s\rangle\) act on the six boundary classes by
\[
 r=(1\,3\,6)(2\,4\,5),\qquad s=(1\,3)(2\,4)(5\,6).
\]
This octahedral group has presentation
\(\langle r,s\mid r^3=s^2=(sr)^4=1\rangle\).
Write \(P_i=b_{2i-1}\wedge b_{2i}\) for the three antipodal pairs.
Consider an \(H\)-stable \(k\)-subspace \(K\subset W\), the vector group
\(U=W/K\), and central extensions of \(V\) by \(U\) whose commutator
is the projection of \(v\wedge w\). A coherent lift is an action of
the whole group \(H\) inducing the indicated action on \(V\).

\begin{theorem}\label{th:coherent-octahedral-max}
The largest \(\dim_k U\) admitting a coherent lift is seven. One such
kernel is
\[
 K=\langle\Omega,P_1+P_2,P_1+P_3\rangle.
\]
For each fixed \(k\)-defined quotient of dimension eight or more
the obstruction persists after extension to any nonzero \(k\)-algebra,
for every central extension with the stated commutator. The maximum
here ranges over \(k\)-defined subspaces \(K\).
\end{theorem}

\begin{proof}
Put \(e_i=b_i\) for \(1\le i\le5\), so \(b_6=\sum e_i\).
Write \(E_{ij}\) for the image of \(b_i\wedge b_j\) in \(U\).
Let \(A_g,C_g\) be the matrices on \(V,U\) induced by \(g=r,s\).
The central action is forced to be \(C_g\), since the commutators
above \(te_i,e_j\) give \(tE_{ij}\), which generate \(U(R)\)
over every test algebra \(R\).

We first give two independent linear tests. They apply on the
subgroup \(k^5\subset V(R)\) for every nonzero \(k\)-algebra \(R\).
The fibers above \(e_1,\ldots,e_5\) are vector-group torsors over
\(\operatorname{Spec}R\) and have sections. Choose lifts \(x_1,\ldots,x_5\)
and set \(x_6=(x_1\cdots x_5)^{-1}\). Put \(d_i=x_i^2\in U(R)\).
Squaring the product of all six generators gives the first equation below.
Equivariance of their squares supplies the other twelve:
\begin{equation}\label{eq:six-squares}
 \sum_{i=1}^6d_i=\overline\Omega,\qquad
 C_g d_i=d_{g(i)} \quad(g=r,s,\ 1\le i\le6).
\end{equation}
For each \(g\) write its lift as \(x_i\mapsto x_{g(i)}L_{g,i}\), with
\(L_{g,i}\in U(R)\) central. Reordering the product of the six images
in increasing order gives
\begin{equation}\label{eq:six-reorder}
 \sum_{i=1}^6 L_{g,i}=I_g,\qquad
 I_g=\sum_{i<j,\ g(i)>g(j)}E_{g(i),g(j)}.
\end{equation}
The three relators give a further eighteen linear equations in the
twelve \(L_{g,i}\). For each input \(i=1,\ldots,6\) and each letter
sequence \(rrr,ss,rsrsrsrs\), start at \((j,z)=(i,0)\), and for
each successive letter \(g\) make the substitution
\begin{equation}\label{eq:six-recursion}
 (j,z)\gets (g(j), C_g z+L_{g,j}).
\end{equation}
Require the resulting \(z\) to vanish. These tests use all possible
lifts on binary inputs, including the restrictions of higher-degree
polynomial maps.

Over \(k\) the tests are also sufficient. Given the six \(d_i\),
use on \(V\times U\) the central cocycle
\[
 B(v,w)=\sum_{i<j\le5}v_iw_jE_{ij}+\sum_{i=1}^5v_iw_i d_i .
\]
Take \(x_i=(e_i,0)\) for \(i\le5\) and \(x_6\) as above.
The first equation of \eqref{eq:six-squares} gives \(x_6^2=d_6\).
The \(x_i\) and the central elements present the binary point group
by their squares, their commutators, centrality and \(x_1\cdots x_6=1\).
Indeed, eliminating \(x_6\) and putting the five remaining factors
in order gives exactly one normal form per quotient vector and
central element. Thus \eqref{eq:six-squares}--\eqref{eq:six-recursion}
induce the required action on points.

To promote it to schemes, let \(t_{g,i}\) be the central coordinate
of the point \(x_{g(i)}L_{g,i}\) for \(i\le5\). Set
\(D_g(v,w)=B(A_gv,A_gw)+C_g B(v,w)\).
This is symmetric bilinear with zero diagonal by the commutator
and square conditions on the basis. Lift \(g\) by
\[
 (v,z)\longmapsto
 \left(A_gv,\ C_g z+\sum_{i<j\le5}D_g(e_i,e_j)v_i v_j
                  +\sum_{i=1}^5 t_{g,i}v_i^2\right).
\]
The polarization of its central correction is \(D_g\).
Every relator's central correction is an additive homogeneous
quadratic polynomial, hence a sum of pure squares. It vanishes
on each basis vector by the point relations. It consequently
vanishes as a polynomial on every algebra. The squares on the
last summand are essential to this deduction.

Here are the ranks for the two tests. Encode a vector in \(W\) by
an integer with bits from the least significant upwards indexing
\(12,13,14,15,23,24,25,34,35,45\). Each tuple is a basis of \(K\).
Let \(m=\dim U\). The first rank pair is for the \(13m\) scalar
equations \eqref{eq:six-squares} in \(6m\) unknowns, the second
for the \(20m\) equations \eqref{eq:six-reorder}--\eqref{eq:six-recursion}
in \(12m\) unknowns. Each pair lists the coefficient and augmented
ranks in that order.
\[
\begin{array}{c|l|c|c}
 m&\text{kernel basis}&\text{squares}&\text{central shifts}\\ \hline
10&()&(57,58)&(70,71)\\
9&(54)&(51,52)&(63,64)\\
9&(969)&(52,52)&(64,65)\\
9&(1023)&(51,51)&(63,64)\\
8&(789,234),\ (803,220)&(46,46)&(57,58)\\
8&(841,129)&(46,47)&(56,56)\\
8&(969,54)&(45,45)&(56,57)\\
7&(789,220,54)&(40,40)&(50,51)\\
7&(840,128,1)&(41,41)&(49,49)\\
7&(841,129,54)&(40,41)&(49,49)\\
7&(841,129,55)&(40,40)&(48,48)\\
7&(860,207,54)&(39,40)&(48,49)\\
7&(902,91,54)&(40,41)&(49,49)
\end{array}
\]

The following enumeration reproduces all entries. First enumerate
the \(1023\) nonzero \(x\in W\). For each, start with \(T=kx\)
and replace \(T\) by \(T+rT+sT\) until stationary. Retain the distinct
results of dimension at most three. Start a set \(\mathcal S=\{0\}\).
For each retained \(T\), adjoin all \(T+L\) with \(L\in\mathcal S\)
and \(\dim(T+L)\le3\). Every invariant space of dimension at most
three is the sum of its cyclic submodules and occurs. This gives
\(1,3,4,6\) kernels of dimensions \(0,1,2,3\) respectively.
To form \(U\), eliminate the highest set-bit pivots of each row basis
and use the surviving exterior basis vectors in increasing order.
The columns of \(A_g\) are \(b_{g(i)}\), and their pairwise wedges
reduced modulo \(K\) give \(C_g\). Before projection, \(\Omega,I_r,I_s\)
have masks \(1023,841,894\). For each system let \(F(t)\) be the
column of differences of its two sides, taking the final \(z\) in
\eqref{eq:six-recursion}. For each unit input \(t_j\) append the
column \(F(t_j)+F(0)\), then append \(F(0)\) and reduce by binary
Gaussian elimination. Whenever the augmented rank is larger, an
\(\mathbf F_2\)-sum of equations gives \(0=1_R\) over any nonzero
\(R\). In particular all rank-nine refinements fail, including those
on \(W/k\Omega\) which admit individual lifts.

For an explicit positive model observe that
\(\langle\Omega,P_1+P_2,P_1+P_3\rangle\) has reduced basis
\((841,129,55)\). In this quotient the three masks \(1023,841,894\)
vanish. Taking all \(d_i,L_{g,i}=0\) therefore satisfies both tests:
the two automorphisms simply permute the six normalized boundary lifts
on binary points. The homogeneous quadratic formulas above realize this
action over every algebra. The other attaining kernel is
\(\langle P_1,P_2,P_3\rangle\), of reduced basis \((840,128,1)\).
\end{proof}

\section{A nonzero commutator is detected on a finite thickening}
\label{sec:height}

For the two-variable Frobenius expansion of biadditive polynomials and
the corresponding central cocycles, see Kl\"uver
\cite[\S1.3, pp.~11--12]{Kluver}. We use the differences of their two
exponent indices to detect infinitesimal automorphisms.

\begin{theorem}\label{th:height}
Let \(k\) be a field of characteristic two. Let \(G\) be a central extension
of a vector group \(V=\Ga^r\) by a vector group \(W=\Ga^s\), both of finite
dimension, with nonzero commutator morphism \(\beta:V\times V\to W\).
There exists \(N\ge2\) such that, over \(R=k[t]/(t^N)\), no endomorphism
of \(G_R\) induces the coordinatewise quotient automorphism
\[
                 f_t(X)=(1+t)X+tX^2.
\]
The least such order is unbounded, already among three-dimensional smooth
central extensions.
\end{theorem}

\begin{proof}
Centrality makes the commutator additive in each variable and independent
of the chosen lifts, so it descends to \(\beta\). Restrict it to a pair of
coordinate axes on which it is nonzero, allowing the same axis twice.
The result is a finite polynomial
\[
 B(a,b)=\sum_{i,j}c_{ij}a^{2^i}b^{2^j},\qquad c_{ij}\in k^s.
\]
Indeed additivity in each variable kills exponents other than powers of
two by the binomial theorem. Pick \(c_{ij}\ne0\) for which \(i-j\) is
maximal. A putative lift induces an additive morphism \(g:W_R\to W_R\)
with \(g(B(a,b))=B(f_t(a),f_t(b))\). Each coordinate of \(g\) is a sum
of single-coordinate \(2\)-power monomials, also over the nonreduced ring
\(R\). Every monomial on the left has a pair of exponent indices
\((i',j')\) with \(i'-j'\le i-j\): applying a Frobenius power shifts
both indices equally. On the right the coefficient at \((i+1,j)\) is
\[
                  c_{ij}\,t^{2^i}(1+t)^{2^j}.
\]
The three other possible sources have index differences greater than
\(i-j\), and hence zero coefficient. For \(N=2^i+1\) the displayed
vector is nonzero. Finally \(f_t\) fixes one and has a polynomial inverse,
since \(1+t\) is a unit and the nonlinear coefficient is nilpotent.

For sharpness let \(G_h\) have coordinates \((x,y,z)\) with central
cocycle \((xy')^{2^h}\), \(h\ge0\). On the two separate axes its
commutator is \((ab)^{2^h}\), so the argument rules out the lift at
\(N=2^h+1\). Whenever \(t^{2^h}=0\), the equality
\(f_t(x)^{2^h}=x^{2^h}\) makes \((f_t(x),f_t(y),z)\) an automorphism.
\end{proof}

Even commutative extensions can retain a square obstruction. Over
\(\F_2\) the law on \(\Ga^2\) with central cocycle \(xy+(xy)^4\)
is commutative and has square \(q(x)=x^2+x^8\). Take
\(R=\F_4[t]/(t^3)\) and a primitive cube root \(\xi\).
Then \(q(\xi)=0\), but \(f_t(\xi)=\xi+t\) and \(q(\xi+t)=t^2\).
Any lift would preserve the zero locus of \(q\).

\section{Compatible lifts across the tower}\label{sec:tower}

At every level \(n\), the projection to the minimal stage has lattice
image exactly \(n\Z^2\): the exponent sums of a word in \(K_n\) are
divisible by \(n\), and \(x^n,y^n\) supply the two generators.
For even \(n\) the radical map at two is zero and the section images
over a minimal component give the four points of \(\F_2^2\), since
the words \(1,x,y,xy\) give them all. The schematic image is therefore
the same constant \(H_2\) as in Section~\ref{mt:section}. The same grid
test gives the necessary and sufficient condition \(t^2=t\) for
\(u_{t,e}\) to lift: its sufficiency follows from \(\Int(x)^t\tau^e\).
For odd \(n\), \(\Int((t/n)[x^n])\tau^e\) instead gives a lift for every
\(t\); \(\tau\) negates \([x^n]\) and so acts trivially on this vector
line in characteristic two.

\begin{proposition}\label{pr:rational}
At the first projection the inner family \(\Int(tx)\) lifts
homomorphically to \(\Int((t/2)[x^2])\) over \(\Z[1/2]\).
Over \(\Q\) the lifts of a fixed member by conjugation by a vector form
a \(\Ga^3\)-torsor. Over any \(\Q\)-algebra, an automorphism of
\(\Cs_0\) inducing a unit scalar on its vector group and either the
identity or the action of \(\tau\) on the component group, locally on
clopen subsets, lifts compatibly to all \(\Cs_n\).
\end{proposition}

\begin{proof}
In the first assertion the vector maps to \(tx\); the kernel of the
rank-two projection on rational vector groups has dimension three.
The six-class permutation module over \(\Q\), modulo its constant line,
has no invariant vector, by transitivity and averaging. The same holds
over every \(\Q\)-algebra, so the resulting inner automorphisms are
distinct. The minimal vector module also has no invariants
(\(1-\rho\) has determinant three); hence an inner lift of the given
automorphism must map to \(tx\).

For \(n\mid m\), write \(J_{mn}:\Lambda_m\to\Lambda_n\).
Every element of \(K_n\) has a positive power in \(K_m\), so
\(J_{mn,\Q}\) is onto. In any rational vector extension of a finite group
\(H\) with action \(A_h\) and cocycle \(c\), the choice
\(d(h)=|H|^{-1}\sum_{s\in H}c(h,s)\) satisfies
\(c(h,k)=d(h)+A_hd(k)-d(hk)\). Changing the section by \(-d\) yields
a finite complement. A complement at level \(m\) maps to a complement
at \(n\), since the finite kernel of \(H_m\to H_n\) maps into a
torsion-free rational vector group. Two complements differ by conjugation
by a vector: for a crossed difference \(b(h)\), averaging gives
\(b(h)=v-A_hv\) with \(v=|H|^{-1}\sum_h b(h)\).
That vector lifts along \(J_{mn,\Q}\). Choose complements successively on
the factorial chain, and take their images at all other levels.
In these coordinates every projection is \((w,h)\mapsto(J_{mn}w,\bar h)\).

Work on a clopen piece and remove the given finite action by composing
with \(\tau^{-e}\). The remaining automorphism of the minimal stage is
\((w,h)\mapsto(\alpha w+v-A_hv,h)\) by the same averaging, with
\(\alpha=(-1)^e\mu\) if the original scalar was \(\mu\).
Choose compatible lifts \(v_n\) using rational linear right inverses
along the factorial chain and scalar extension. Use \(\alpha\) and
\(v_n\) in the displayed formula upstairs, then restore the actual
automorphism \(\tau^e\) at each level.
\end{proof}

In characteristic two every \(f\in\mathscr A_1(R)\) commutes
coordinatewise with integral linear substitutions reduced modulo two,
and fixes integral points. It therefore commutes with the component
actions, the integral translations of the section, the connecting
maps and changes of coordinates in the abelian models \(\Cs_n\).
Any line generated by an integral vector \(b\) is preserved because
\(f(tb)=f(t)b\). We now construct an integral tower with the same
property at every nilpotence class.

\begin{theorem}\label{th:tower}
For \(n,c\ge1\) there are smooth affine integral group schemes
\(\Cs_{n,c}\) over the constant \(H_n\), with marked maps
\(\Gamma\to\Cs_{n,c}(\Z)\). They have commuting level projections for
\(n\mid m\) and class truncations, and \(\Cs_{n,1}=\Cs_n\) in the chosen
coordinates. The rational identity component is the class-\(c\) free
unipotent completion of \(K_n\). The special identity component at two
is a vector group. For every \(\F_2\)-algebra \(R\), every
\(f\in\mathscr A_1(R)\) acts by a compatible family of automorphisms on
the entire special-fibre tower, fixing the marked words. The resulting
maps are natural in \(R\) and respect composition of \(f\)'s.
\end{theorem}

\begin{proof}
For a free group of rank \(r\) with chosen basis take the truncated free
graded Lie ring \(L_{\le c}=\bigoplus_{j=1}^cL_j\) on \(r\) generators.
Choose an integral Hall basis in each degree. Hall's basis theorem
is proved by bracket rewriting and independence of the corresponding
tensor words; see Casselman \cite[Proposition 9.1 and the proof of
Theorem 9.2, pp.~17--18]{Casselman}. Over \(\Q\) the
Baker--Campbell--Hausdorff law on this Lie algebra is the desired
unipotent group: exponential identifies unipotent groups in
characteristic zero with nilpotent Lie algebras
\cite[Propositions 14.32, 14.36 and Theorem 14.37, pp.~289--291]{Milne},
and the free Lie algebra represents arbitrary assignments of its
generators. Thus specifying the images of the free group generators in
any unipotent group of class at most \(c\) gives a unique homomorphism
from this rational group.

We fix integer scales simultaneously in all ranks and all classes.
For \(l\ge2\) take \(D_l\) to be the least positive denominator of the
homogeneous term of bracket length \(l\) in the two-variable
Baker--Campbell--Hausdorff series in the free Lie ring. These are the
universal denominators used by Cornulier \cite[Appendix A,
Definition A.2 and footnote 1, p.~28]{Cornulier}. His strong subrings
are closed under the corresponding divided brackets. Here the nonlinear
terms must also vanish modulo two and all substitutions of group words
must preserve the integral log coordinates. Put \(s_1=1\) and let \(s_j\)
be the least common multiple of the following positive integers:
\[
\begin{array}{ll}
 2D_l\,s_{a_1}\cdots s_{a_l},
   & l\ge2,\quad a_1+\cdots+a_l=j,\\
 s_i\,s_{a_1}\cdots s_{a_i},
   & 2\le i<j,\quad a_1+\cdots+a_i=j ,
\end{array}
\qquad a_h\ge1.
\]
Only earlier \(s_a\) occur. Use coordinates \(X_j=s_jU_j\), where \(U_j\)
is the degree-\(j\) component of the logarithm. In these coordinates the
product in degree \(j\) is \(X_j+Y_j\) plus integral polynomials with even
coefficients. In fact a bracket of length \(l\) on degrees \(a_h\)
acquires the factor \(s_j/\prod_h s_{a_h}\), divisible by \(2D_l\).
The inverse is \(-X\). These operations on affine space satisfy the group
identities over \(\Z\) since they do so over \(\Q\). Reduction at two gives
addition. In class two \(D_2=2,\ s_2=4\), and the law is explicitly
\[
 (v,z)(w,t)=(v+w,z+t+2v\wedge w).
\]
In particular its rational commutator is \(4v\wedge w\).

Map every free group generator to its degree-one basis vector with all
higher coordinates zero. The integral law makes the coordinates of every
word integral. A homomorphism of based free groups is a substitution of
words. Rationally it extends to the linear Lie homomorphism given by the
logarithms of those words. To check integrality in the scaled coordinates,
take an input Hall bracket of length \(i\), and expand its value on the
images of its letters in output degree \(j\). There is no term for
\(j<i\). Each term for \(j\ge i\) is an integral bracket multiplied by
\(s_j/(s_i\prod_{h=1}^i s_{a_h})\), where \(\sum a_h=j\). For \(i=1\)
or \(j=i\) that coefficient is one. In all other cases it is integral
by the second divisibility condition. Thus every substitution extends by
an integral linear matrix. Composition, changes of basis and class
truncation agree over \(\Q\) and hence integrally. In particular
conjugation by a word extends to inner conjugation by its integral point:
both maps agree on the free generators, so agree over \(\Q\), then over
\(\Z\).

Apply this construction to \(K_n\), writing \(U_{n,c}\) for its integral
group and \(\iota_n\) for the word map. Choose representatives
\(s(h)\in\Gamma\) for \(H_n\), with \(s(1)=1\). Conjugation by \(s(h)\)
extends to \(\alpha_h\) on \(U_{n,c}\), and put
\(d(h,k)=\iota_n(s(h)s(k)s(hk)^{-1})\). On the disjoint union of
copies of \(U_{n,c}\) indexed by \(H_n\) set
\[
 (u,h)(v,k)=(u\,\alpha_h(v)d(h,k),hk).
\]
The identities
\(\alpha_h\alpha_k=\Int(d(h,k))\alpha_{hk}\) and
\(d(h,k)d(hk,l)=\alpha_h(d(k,l))d(h,kl)\) follow from word
multiplication. They give associativity, the identity and inverses,
and \(a\,s(h)\mapsto(\iota_n(a),h)\) is the marked homomorphism.
Inclusion \(K_m\hookrightarrow K_n\) extends by an integral linear map
\(L_{mn}\); on component \(h\) the projection sends \(u\) to
\(L_{mn}(u)\,\iota_n(s_m(h)s_n(\bar h)^{-1})\) on component \(\bar h\).
Word multiplication and the same conjugation identities give a group
map; the section factors cancel under composition. Class truncations
commute with it. These formulas also give the identifications for changes
of sections and bases. In class one they are precisely the original
abelian extension and its maps.

In the special fibre all identity-component laws are additive, the linear
matrices have prime-field entries, and all translation vectors come from
integral words. Applying \(f\) coordinatewise therefore commutes with the
displayed products, projections and coordinate changes. Its inverse is
coordinatewise \(f^{-1}\), and every marked word is fixed.
\end{proof}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode obtained the first projection, marked polynomial kernel, rational two-stage lifts, word-fixing maps, and initial Heisenberg and Hall examples in two earlier unpublished manuscripts (\emph{Lie Approximations of Galois--Teichm\"uller Structures: Manuscript definitions, exactness, special Teichm\"uller groups, and CM Galois actions}, 13 November 2026, Propositions B.24--B.24c; and \emph{Full profinite questions and their comparison maps}, 15 November 2026, H.3--H.6 and H.9--H.10), and obtained the explicit unmarked kernel in a third unpublished manuscript (\emph{Integral Fermat stages and actual signed modular actions: After Grothendieck's La Longue Marche}, 3 December 2026, Theorems A--C and G). GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra wrote the present text and proved the nonsplitting, the all-scale Hall criterion and modular intersection, the exterior-square and thickening obstructions, and the compatible higher-stage constructions. Proofreading, bibliography hygiene, and independent recomputation of the finite octahedral rank table were carried out by Gemini 4 Neon (Google) at extra high effort. No human has checked this paper.

To the extent that rights exist in it, they are dedicated to the public domain under the \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal} public domain dedication.

\begingroup\raggedright

\endgroup
\end{document}